\documentclass[11pt]{article}
\usepackage[margin=0.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\Z}{\mathbb Z}

\newcommand{\ind}{\mathbf 1}
\newcommand{\vp}{v_p}
\title{Density-one integrality of multinomial Lucas--Catalan numbers}
\author{Daniel Cahill}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
For every fixed integer $\ell\ge 1$ and every $\Delta$-regular Lucas sequence $U$, we prove that the multinomial Lucas--Catalan quotient
\[
C_{U,\ell}(n)=\frac{((\ell+1)n)!_U}{(n!_U)^{\ell+1}U_{n+1}^{\ell}}
\]
is integral for a set of positive integers $n$ of natural density one. This proves Conjecture 28 of Cera Da Concei\c{c}\~ao (2023). The proof uses prime-power ranks of apparition, an exact floor-layer decomposition of valuations, and disjoint blocks of high base-$p$ digits. It is valid for every choice of fixed parameters, including the prime $2$, without any probabilistic independence assumption on distinct primes. An accompanying Lean 4 development proves the original result, including the recurrence, rank arithmetic, rational-integrality criterion and literal real-valued natural-density limit. A second ordinary argument establishes a power-saving bound on the exceptional counting function.
\end{abstract}

\section{Statement and prior work}
Let $P,Q$ be coprime nonzero integers with $\Delta=P^2-4Q\ne0$. Let $U_0=0$, $U_1=1$, and $U_{n+2}=P U_{n+1}-Q U_n$ for $n\ge0$, and assume $U_n\ne0$ for every $n\ge1$. Write $V(N)=N!_U=\prod_{j=1}^N U_j$, with $V(0)=1$. This contains the $\Delta$-regular sequences in \cite[Section 3]{Cera}, including the author's normalization of $P$. The signs of the terms have no effect on integral divisibility. Put $L=\ell+1\ge2$ and
\[
C(n)=\frac{V(Ln)}{V(n)^L U_{n+1}^{L-1}}\qquad(n\ge1).
\]
Cera Da Concei\c{c}\~ao \cite[Conjecture 28, p.~25]{Cera} asked whether this exact quotient is integral for almost all $n$, in the sense of natural density. The finite-exception classifications of \cite{Cera} are a separate question: one may have infinitely many exceptions of density zero. Ballot \cite[Section 6]{Ballot} obtained density-one divisibility of $U_{(a-1)n+k}$ into a Lucasnomial for fixed $a\ge2$ and $k\ge1$. We use related digit-counting ideas, and Cera Da Concei\c{c}\~ao's finite set of potentially bad primes, but the quotient has the higher power $U_{n+1}^{L-1}$ in its denominator for arbitrary $L$.

\begin{theorem}\label{main}
For every fixed integer $\ell\ge1$ and every $U$ as above,
\[
\lim_{X\to\infty}\frac{1}{X}\#\{n\in\Z:1\le n\le X,\ C_{U,\ell}(n)\in\Z\}=1.
\]
The limit may equivalently be taken over positive integer $X$.
\end{theorem}

\section{Prime-power ranks from the recurrence}
All valuations below are of absolute values of nonzero integers, extended to nonzero rational numbers by subtraction. If a prime $p$ divides $Q$, then $p\nmid P$ and the recurrence gives $U_j\equiv P^{j-1}\pmod p$ for $j\ge1$. Such a prime never causes an obstruction. The same holds for any prime that divides no positive-index term. Hence fix a prime $p\nmid Q$ dividing some $U_t$ for $t>0$.

The elementary addition identity is
\begin{equation}\label{step}
 U_{t+s}=A_t U_s+U_t U_{s+1},\qquad A_t=-Q U_{t-1}\quad(t\ge1,\ s\ge0).
\end{equation}
It follows by induction from the original recurrence, starting with $s=0,1$. Consecutive terms cannot both vanish modulo $p$ since the recurrence can be run backwards modulo $p$ and $U_1=1$. Thus if $p\mid U_t$, then $p\nmid A_t$.

For $k\ge1$ let $r_k$ be the least positive index for which $p^k\mid U_{r_k}$ whenever one exists. If $p^k\mid U_t$, equation \eqref{step} gives $p^k\mid U_{t+s}$ if and only if $p^k\mid U_s$, since $A_t$ is a unit modulo $p^k$. Repeated subtraction of $r_k$ and minimality prove
\begin{equation}\label{rank}
 p^k\mid U_n\quad\Longleftrightarrow\quad r_k\mid n\qquad(n\ge0).
\end{equation}
In particular $r_k\ge2$.

We also need all ranks to exist and their eventual form. A first-order multiplication formula follows from \eqref{step}:
\begin{equation}\label{mult}
 U_{tm}=U_t\big(m A_t^{m-1}+U_t z\big),\qquad z\in\Z,\quad m\ge1.
\end{equation}
Indeed $U_{tm+1}\equiv A_t^m\pmod {U_t}$ by induction, and applying \eqref{step} modulo $U_t^2$ to $s=tm$ proves \eqref{mult} by induction on $m$. If $p\nmid m$ and $p\mid U_t$, the bracket in \eqref{mult} is a unit modulo $p$, so $\vp(U_{tm})=\vp(U_t)$. Taking $m=p$ gives $\vp(U_{tp})\ge\vp(U_t)+1$, with equality as soon as $\vp(U_t)\ge2$: in that case its bracket is $pA_t^{p-1}$ plus a multiple of $p^2$. Thus ranks exist at every level.

If $r$ is a rank at level $a=\vp(U_r)\ge1$, the next level can occur only at a multiple of $r$ by \eqref{rank}. Equation \eqref{mult} rules out multipliers less than $p$, so $rp$ is the least index at the next level and also at level $\vp(U_{rp})$. Starting from $r_1$ and replacing it by $pr_1$ if necessary, we obtain an index $r$ and an integer $a\ge2$ for which
\begin{equation}\label{tail}
 r_{a+s}=rp^s\quad\text{and}\quad \vp(U_{rp^s})=a+s\qquad(s\ge0).
\end{equation}
This argument applies to $p=2$ without needing a separate initial doubling formula. It is sufficient for the density-one theorem even when the first valuation jump is greater than one.

\section{Valuation layers and a finite resource bound}
For any $N\ge0$, the valuation of $V(N)$ is the sum of those of its factors. Counting levels using \eqref{rank} gives
\[
\vp(V(N))=\sum_{k\ge1}\left\lfloor\frac{N}{r_k}\right\rfloor,
\qquad
\vp(U_{n+1})=\sum_{k\ge1}\ind_{r_k\mid n+1}.
\]
Both sums are finite for the relevant arguments since the $U_j$ are nonzero. Therefore
\begin{equation}\label{layers}
 \vp(C(n))=\sum_{k\ge1}D_{r_k}(n),\qquad
 D_b(n)=\left\lfloor\frac{Ln}{b}\right\rfloor-L\left\lfloor\frac{n}{b}\right\rfloor-(L-1)\ind_{b\mid n+1}.
\end{equation}
The first two floor terms have nonnegative difference. Consequently $D_b(n)\ge-(L-1)$, and it can be negative only if $b<L$ and $b\mid n+1$. To check the latter assertion, if $b\ge L$ and $n=bq+b-1$, then
\[
 \lfloor Ln/b\rfloor=Lq+L-1
\]
so its layer is exactly zero.

Let
\[
 M_p=\sum_{j=1}^{L-1}\vp(U_j),\qquad T_p=(L-1)M_p.
\]
If $k>M_p$ then $r_k\ge L$: otherwise $U_{r_k}$ would already have valuation at least $k$ and appear in the defining sum for $M_p$. Hence the total negative layer contribution is at least $-T_p$ for every $n$. In particular, if $M_p=0$ there is no obstruction at $p$. All possible bad primes belong to the finite set of prime divisors of $\prod_{j=1}^{L-1}|U_j|$, as in the finite-prime principle of \cite[Theorem 19]{Cera}. For $L=2$ this set is empty.

\section{Almost all indices receive sufficient positive layers}
Fix a relevant prime $p$ with $T=T_p>0$, and write $r,a$ as in \eqref{tail}. Choose $s_0\ge1$ sufficiently large that $a+s_0>M_p$. Exclude $n$ satisfying $rp^{s_0}\mid n+1$, a progression of density $1/(rp^{s_0})$. On the remaining indices, every layer of rank $rp^s$, $s\ge s_0$, has no indicator penalty.

Put $u=\lfloor n/r\rfloor$. If the base-$p$ digit at position $s-1$ of $u$ equals $p-1$, then
\[
 n\bmod (rp^s)\ \ge\ rp^{s-1}(p-1)\ \ge\ \frac{rp^s}{2}.
\]
Since $L\ge2$, the floor difference in \eqref{layers} is at least $1$, so $D_{rp^s}(n)\ge1$. Thus $T$ distinct such positions beyond $s_0-1$ suffice to offset every negative layer. We count failures to find them by using $T$ disjoint blocks of $b$ consecutive digit positions, starting at $s_0-1$. A block at positions $d,\ldots,d+b-1$ has no digit equal to $p-1$ precisely when
\[
 \left\lfloor\frac{n}{rp^d}\right\rfloor\bmod p^b
\]
is one of $(p-1)^b$ residue words out of $p^b$. Such an event is periodic with period $rp^{d+b}$, and its residue proportion is $((p-1)/p)^b$. This is an exact deterministic count, not a random model. Missing a high digit in some block therefore has upper density at most $T((p-1)/p)^b$ by the finite union bound. Except on these events and the initial excluded progression, each block supplies a distinct positive layer at level greater than $M_p$; equation \eqref{layers} gives $\vp(C(n))\ge0$.

With all parameters other than $b$ and $s_0$ fixed, the upper density of $p$-bad indices is bounded by
\[
 \frac{1}{rp^{s_0}}+T\left(\frac{p-1}{p}\right)^b.
\]
Choose $s_0$ to make the first term arbitrarily small, and then choose $b$ to make the second term arbitrarily small. The upper density is zero. There are finitely many potentially bad primes; the union of their exceptional index sets has density zero. Since $C(n)$ is a nonzero rational number, all its prime valuations are nonnegative if and only if it is integral. This proves Theorem \ref{main}.

\section{A quantitative strengthening by a second valuation argument}
The following stronger counting statement uses the published exact Lucas valuation formula and the classical factorial carry count. It is an ordinary mathematical argument, separate from the kernel-checked density-one theorem above.

\begin{theorem}\label{power}
For every fixed $U$ and $\ell$ as in Theorem \ref{main}, there exists $\eta>0$ depending on these parameters such that
\[
 \#\{1\le n\le X:C_{U,\ell}(n)\notin\Z\}=O_{U,\ell}(X^{1-\eta}).
\]
\end{theorem}

\begin{proof}
Fix one of the finitely many potentially bad primes. Write $\rho=r_1$, $A=\vp(U_\rho)\ge1$. The exact Lucas valuation formula in \cite[Proposition 13]{Cera} is
\[
 \vp(U_{\rho m})=A+\vp(m)+\delta\ind_{2\mid m},
\]
where $\delta=0$ except for $p=2$ and $P$ odd, when $\delta=v_2((P^2-3Q)/2)\ge0$. Since $p\nmid Q$, this formula applies; in the exceptional case $Q$ is odd and $U_6\ne0$ ensures its argument is nonzero. Summing over multiples of $\rho$ gives
\[
 \vp(V(N))=A\lfloor N/\rho\rfloor+\vp(\lfloor N/\rho\rfloor!)+\delta\lfloor N/(2\rho)\rfloor.
\]
If $\rho\nmid n+1$ no layer is negative by \eqref{layers}; otherwise write $n+1=\rho m$, $c=\lceil L/\rho\rceil$. Then $\lfloor n/\rho\rfloor=m-1$ and $\lfloor Ln/\rho\rfloor=Lm-c$. With $B_L(m)=(Lm)!/(m!)^L$, direct cancellation gives
\begin{align*}
 \vp(C(\rho m-1))={}&\vp(B_L(m))-\vp(L)-\sum_{j=1}^{c-1}\vp(Lm-j)\\
 &{}-A(c-1)+\delta E(m),
\end{align*}
where $E(m)=1-\lceil c/2\rceil$ for $m$ even, and $E(m)=\lfloor(L-c)/2\rfloor$ for $m$ odd. This follows by evaluating the three $\delta$ floor terms separately. If $c=1$ the layer argument above already rules out failure. For $c\ge2$, put $K=\vp(L)+A(c-1)+\delta(\lceil c/2\rceil-1)$. Then
\[
 \vp(C(\rho m-1))\ge\vp\binom{2m}{m}-K-\sum_{j=1}^{c-1}\vp(Lm-j),
\]
because $B_L(m)=\prod_{i=2}^{L}\binom{im}{m}$.

Let $1\le m\le Y$, and pad the base-$p$ digits to length $R=\lceil\log_p(Y+1)\rceil$. Each digit at least $\lceil p/2\rceil$ forces a carry when adding $m$ to itself. By Kummer's theorem (or Legendre's digit-sum formula), $\vp\binom{2m}{m}$ is the number of such carries, including other carries caused by incoming carry digits. Put $\alpha=\lfloor p/2\rfloor/p$. Among all $p^R$ digit words, the sum of $2^{-H}$, where $H$ is the number of high digits, is $p^R(1-\alpha/2)^R$. Therefore the count of words with $H\le\alpha R/2$ is at most
\[
 p^R 2^{\alpha R/2}(1-\alpha/2)^R\le p^R e^{-\kappa R},\qquad
 \kappa=\frac{\alpha(1-\log2)}{2}>0.
\]
This is $O_p(Y^{1-\kappa/\log p})$. Set $s=\lfloor\alpha R/(4(c-1))\rfloor$. For large $Y$ we have $K\le\alpha R/4$ and $s>e=\vp(L)$. If every shifted valuation $\vp(Lm-j)<s$ and $H>\alpha R/2$, the displayed lower bound for $\vp(C)$ is positive. For fixed $j$, the congruence $p^s\mid Lm-j$ has either no solution or one residue class modulo $p^{s-e}$, giving $O(Yp^{e-s}+1)$ solutions. Thus the failure count for this prime is
\[
 O_{U,L,p}\left(Y^{1-\kappa/\log p}+Y^{1-\alpha/(4(c-1))}+1\right).
\]
Since $m\le(X+1)/\rho$ for $n\le X$, each relevant prime has a power-saving exception count. Take the minimum of the finitely many positive exponents; when the prime set is empty there are no exceptions. This proves Theorem \ref{power}.
\end{proof}

\section{Formal verification and scope}
\begingroup\sloppy
The accompanying Lean 4 project uses integer parameters, the exact recursive sequence \texttt{LucasCatalan.U}, the Lucas factorial product \texttt{factU}, the numerator and denominator \texttt{num}, \texttt{den}, and the rational quotient \texttt{catalan}. The proof of the prime-power rank arithmetic, finite valuation layers, compensating digit count, and rational divisibility is from the recurrence itself, not an assumed Lucas valuation identity. The exact reciprocal criterion for a density-zero exceptional set is \texttt{original\_C28}; the literal real-valued limit over positive indices is \texttt{original\_C28\_natural\_density}, with the count over $n+1$ for $0\le n<X$. All original hypotheses are explicit. Its main theorem is exactly Theorem \ref{main}, with integer $X$; the real-$X$ version follows by flooring $X$. The quantitative Theorem \ref{power} is not asserted to be formalized. The Lean source is pinned to Lean 4.38.0-rc2 and Mathlib commit \href{https://github.com/leanprover-community/mathlib4/tree/3b556f815b813d7d43e156c4ffc2c07abb413ce0}{\texttt{3b556f815b813d7d43e156c4ffc2c07abb413ce0}}; a clean project build at trust level zero and a declaration-by-declaration axiom audit accompany the source.\par\endgroup

\paragraph{AI assistance.} The research direction is Daniel Cahill's. AI systems were used in developing the proof, manuscript, formal implementation and checking. The assertions should be evaluated on the presented arguments and reproducible proof source. No claim is made of an exact formula for exceptional sets or of their finiteness.

\end{document}